%% file: main.tex
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[margin=28mm,headheight=14pt]{geometry}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Finiteness and integrality for fixed surface characters and mapping class group representations}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\OO}{\mathcal O}
\newcommand{\M}{\mathcal M}
\newcommand{\X}{\mathscr X}
\newcommand{\dd}{\mathrm d}
\newcommand{\red}{\mathrm{red}}
\DeclareMathOperator{\Mod}{Mod}
\DeclareMathOperator{\PMod}{PMod}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Sym}{Sym}
\title{Finiteness and integrality for fixed surface characters\\
       and mapping class group representations}
\author{}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let $\Gamma$ be a finite-index subgroup of the mapping class group
of a surface of genus $g$ with $n$ punctures. For $g\geq4$ and
each $r$, the group $\Gamma$ fixes only finitely many rank-$r$
semisimple complex characters of the surface group. For $g\geq5$,
$\Gamma$ itself has only finitely many such characters. In both
cases the representations preserve lattices over rings of integers
of number fields. We prove that the corresponding character schemes
are finite over $\Z$. The proof uses non-archimedean harmonic maps
and a vanishing theorem for multivalued one-forms. At a separating
node, the first-order change of plumbing coordinates detects a
cotangent class. At an elliptic tail, the second-order change detects
the Schwarzian derivative.
\end{abstract}
\setcounter{tocdepth}{1}
\tableofcontents
\clearpage
\input{introduction}
\input{arithmetic}
\input{local}
\input{forms}
\input{separation}
\input{global}
\input{references}

\end{document}

%% file: introduction.tex
\section{Introduction}\label{sec:introduction}

Let $\Sigma_g$ be a closed connected oriented surface, let $D$ be a
set of $n$ distinct points, and put
\[
 \Pi_{g,n}=\pi_1(\Sigma_g\setminus D,*),\qquad \Pi_g=\Pi_{g,0}.
\]
Write $\Mod_{g,n}$ for the group of orientation-preserving mapping
classes preserving $D$ as a set and $\PMod_{g,n}$ for the subgroup
fixing $D$ pointwise. We write $\Mod_g=\Mod_{g,0}$. In the Birman
exact sequence
\begin{equation}\label{eq:birman}
 1\longrightarrow\Pi_{g,n}\longrightarrow\PMod_{g,n+1}
 \longrightarrow\PMod_{g,n}\longrightarrow 1
 \qquad (g\geq2)
\end{equation}
the kernel acts by pushing the last marked point around the punctured
surface \cite[Section~4.2]{FM}.

We study two finiteness questions about this sequence. In a given
rank, does a prescribed finite-index subgroup of the quotient fix
only finitely many characters of the kernel? Does the subgroup
itself have only finitely many characters of that rank? In each
case we also ask whether the characters can be realized by
integral matrices.

By a character over an algebraically closed field we mean the
isomorphism class of a semisimple representation. A complex character
is \emph{integral} if it has a model over a number field $K\subset\C$
preserving a full $\OO_K$-lattice. Thus the eigenvalues of every
group element are algebraic units. One can make the lattice free by
a finite extension of $K$. Write $\X_r(G)$ for the affine character
scheme over $\Z$ of a finitely generated group $G$, as defined in
Section~\ref{sec:arith}. Inner automorphisms act trivially on this
scheme, so the outer action on the surface group defines an action
on $\X_r(\Pi_{g,n})$.

\begin{theorem}[Fixed surface characters]\label{thm:surface}
Let $g\geq4$, $n\geq0$ and $r\geq1$. For every finite-index subgroup
$\Gamma\leq\Mod_{g,n}$, the fixed scheme
\[
                     \X_r(\Pi_{g,n})^\Gamma
\]
is finite over $\Z$. In particular, only finitely many semisimple
complex characters of rank $r$ are fixed by $\Gamma$, and each is
integral. The conjugacy classes around the punctures may vary.
\end{theorem}

\begin{theorem}[Mapping class group representations]\label{thm:mod}
Let $g\geq5$, $n\geq0$ and $r\geq1$. For every finite-index subgroup
$\Lambda\leq\Mod_{g,n}$, the scheme $\X_r(\Lambda)$ is finite over
$\Z$. In particular, up to isomorphism $\Lambda$ has only finitely
many semisimple complex representations of rank $r$, and each is
integral.
\end{theorem}

Both theorems include the pure mapping class group and all its
finite-index subgroups. The rank and the subgroup are fixed in
each assertion. A surface character has finite mapping class group
orbit precisely when its stabilizer has finite index. Thus every
such character is integral in genus at least four. Finiteness need
not persist upon taking the union over stabilizers, as the torsion
characters of rank one illustrate. Nor does finiteness in a given
rank imply that the representations have finite image in characteristic
zero. The action of $\Mod_g$ on $H_1(\Sigma_g,\C)$ is an example.
We make no assertion of reducedness or cohomological rigidity.

\subsection*{Relation to earlier work}

Litt's Conjecture~6.1.7 \cite{Litt} predicts both conclusions for
irreducible fixed surface characters starting in genus three.
Theorem~\ref{thm:surface} proves them from genus four on and answers
the large-genus question of Landesman and Litt
\cite[Question~10.1.3]{LL}. Their finite-image theorem
\cite[Theorem~1.2.1]{LL} applies in the range $r<\sqrt{g+1}$ for
$g\geq2$. Here the genus bounds are independent of the rank.

Theorem~\ref{thm:mod} gives a positive answer to the rigidity
question in \cite[Question~10.1.1]{LL} for $g\geq5$, with rigidity
understood as isolation in the complex character variety.
Its rank-one case implies that every
finite-index subgroup of $\Mod_{g,n}$ has finite abelianization for
$g\geq5$, the corresponding range of Ivanov's conjecture
\cite[Conjecture~6.1.1]{Litt}. Indeed, an infinite finitely generated
abelian group surjects onto $\Z$.

\subsection*{The geometric input}

Let $\M_{g,n}$ be the moduli stack of smooth complex curves with
$n$ ordered marked points. Forgetting the last point gives the
universal punctured curve
\[
                  f\colon\M_{g,n+1}\longrightarrow\M_{g,n}.
\]
A multivalued one-form on a smooth variety $U$ is a rational
one-form $\beta$ in a finite extension $L/\C(U)$. We call it
\emph{admissible} if its coefficients in cotangent frames on $U$
are regular on the finite normalization of $U$ in $L$, and if
$\beta$ is holomorphic on a smooth projective model of $L$.
The first condition is essential even for holomorphic forms.
At a ramification point of a double cover $E\to\mathbb P^1$ by
an elliptic curve, take $x=t^2$. A nonzero invariant differential
$u(t)\dd t$ on $E$ has $u(0)\ne0$, so its coefficient in the
frame $\dd x$ has a pole.
We use the definition on fine levels, with the frames pulled back
from the smooth moduli stack.

\begin{theorem}[Vanishing of multivalued one-forms]\label{thm:geometry}
Let $n\geq0$. Finite \'etale covers of the indicated smooth moduli
stacks are allowed in both assertions.
\begin{enumerate}
\item\label{part:vertical} For $g\geq4$, every admissible one-form
on $\M_{g,n+1}$ vanishes in the direction of the fibers of $f$.
\item\label{part:global} For $g\geq5$, every admissible one-form
on $\M_{g,n}$ is zero.
\end{enumerate}
Here a direction is evaluated in the original cotangent frame
on every sheet of the normalization.
\end{theorem}

The two genus thresholds come from two different nodes. To prove
part~\ref{part:vertical} we split the surface into two components of
genera $2$ and $g-2$. Moving an attaching point on one component
forces a coefficient on the other to vanish. Closedness then
propagates a zero along the moving diagonal. For
part~\ref{part:global} we apply this result to the normalization
of an irreducible one-node curve, of genus $g-1$. Two more tests
involve an elliptic tail. The key point is that a nonzero evaluation
in the elliptic direction would give a holomorphic family of
projective structures over a complete nonisotrivial family of curves.

\subsection*{From geometry to arithmetic}

The bridge is the characteristic polynomial of a pluriharmonic
non-archimedean norm, developed in \cite[Sections~10--11]{BBT}.
Its roots are admissible one-forms. Vanishing of these roots on a
subvariety makes the monodromy there bounded. The first part of
Theorem~\ref{thm:geometry} applies to the adjoint of a projective
extension across \eqref{eq:birman}. The second part applies directly
to representations of mapping class groups.

We first explain why boundedness over local fields implies finiteness
over $\Z$ and the existence of invariant lattices
(Section~\ref{sec:arith}). Section~\ref{sec:local} proves the required
boundedness assuming Theorem~\ref{thm:geometry}.
Sections~\ref{sec:forms}--\ref{sec:global} prove that theorem.

%% file: arithmetic.tex
\section{From local boundedness to finiteness over the integers}\label{sec:arith}

In this section let $G$ be a finitely generated group. Its
representation scheme $\mathcal R_r(G)$ represents
$R\mapsto\Hom(G,\GL_r(R))$ on commutative rings. It is a closed
subscheme of a finite product of copies of $\GL_{r,\Z}$, cut out by
the relations. Define
\[
 \X_r(G)=\Spec\!\left(\OO(\mathcal R_r(G))^{\GL_{r,\Z}}\right).
\]
For a subgroup $\Delta\leq\operatorname{Out}(G)$ let
$S=\X_r(G)^\Delta$ be the closed subscheme cut out by the differences
$a-\sigma^*a$ for all functions $a$ and all $\sigma\in\Delta$.
Allowing $\Delta=1$ includes the entire character scheme.

\begin{lemma}\label{lem:quotient}
The scheme $S$ is of finite type over $\Z$. For each algebraically
closed field $k$, its $k$-points classify the $\Delta$-fixed
isomorphism classes of semisimple $k$-representations of $G$ of
dimension $r$.
\end{lemma}

\begin{proof}
Since $\GL_{r,\Z}$ is reductive, the quotient stack of the
representation scheme maps to $\X_r(G)$ as an adequate moduli
space. Finite type and surjectivity on geometric points follow from
\cite[Theorems~5.3.1, 6.3.3, 9.1.4 and 9.7.5]{Alper}. Over $k$,
a change of basis with suitable powers of a parameter on the blocks
of a composition series degenerates any representation to its
semisimplification. The two have identical invariant values.

For injectivity, suppose $V,W$ are semisimple and give the same
point. For every finite list $g_i\in G$, the coefficients in $T$
and the variables $u_i$ of
\[
            \det\left(TI-\sum_i u_i\rho(g_i)\right)
\]
are integral polynomial invariants on the representation scheme.
Consequently every element of $k[G]$ has the same characteristic
polynomial on $V$ and $W$. The image of $k[G]$ on $V\oplus W$ is a
split semisimple algebra, since its radical annihilates this faithful
semisimple module. For each matrix factor choose a preimage in
$k[G]$ of its central idempotent. Its characteristic polynomial determines the dimension
of the corresponding isotypic component, even in positive
characteristic. This recovers all multiplicities. The bijection is
equivariant for outer automorphisms, which proves the assertion
for $S$. This argument does not require formation of invariants to
commute with reduction modulo a prime.
\end{proof}

A non-archimedean local field $K$ will mean a finite extension of
$\Q_p$ or $\mathbb F_p((u))$. A subgroup of $\GL_r(K)$ is
\emph{bounded} if its closure is compact. Equivalently it preserves
an $\OO_K$-lattice. Indeed, the sum of all translates of the
standard lattice by a bounded subgroup lies inside one fixed
dilate of that lattice. The converse follows from compactness of
$\GL_r(\OO_K)$. Boundedness can be checked after a finite field
extension.

\begin{proposition}[An arithmetic criterion]\label{prop:criterion}
Suppose that, for every non-archimedean local field $K$, each
representation $\rho\colon G\to\GL_r(K)$ which is semisimple over
$\overline K$ and whose geometric character belongs to $S$ has
bounded image. Then $S$ is finite over $\Z$ and its complex
characters are integral.
\end{proposition}

\begin{proof}
Write $S=\Spec A$. Under the hypothesis, any $a\in A$ takes an
integral value on such a representation. To see this, lift $a$ to
an invariant on $\mathcal R_r(G)$ and evaluate it in a basis of
the local invariant lattice. The same observation applies after
extending the local field to realize a geometric character.

\smallskip\noindent
\emph{Characteristic zero.}
A positive-dimensional irreducible component of $S_\Q$ admits a
function $a$ coming from $A$ that is transcendental over $\Q$.
The image of the component under $a$ contains a
nonempty open subset of $\mathbb A^1_\Q$ by constructibility. In
particular, for some prime $p$ there is a $\overline\Q$-point with
$a=1/p$. By Lemma~\ref{lem:quotient} the corresponding semisimple
representation is defined over a number field, since only finitely
many generator matrices are required. Completing at a place above
$p$ contradicts local integrality. Here and below absolute
simplicity of the constituents and their isomorphisms are preserved
by algebraically closed field extensions. For example, simplicity
can be tested by whether the matrices span the full matrix algebra.

It follows that the fraction field of $A/\mathfrak p$ for every
minimal prime $\mathfrak p$ of $A$ with $\mathfrak p\cap\Z=(0)$ is a number field
$F$. Realize the corresponding geometric character over a finite
extension of $F$. The same argument at every finite place gives
\[
                         A/\mathfrak p\subseteq \OO_F.
\]

\smallskip\noindent
\emph{Positive characteristic.}
If an irreducible component of $S_{\mathbb F_p}$ has positive
dimension, choose $a\in A$ whose restriction to the component is
transcendental over $\mathbb F_p$. The generic fiber
of the map defined by $a$ has a point over
$\overline{\mathbb F_p(t)}$ at which $a=t$. Realize its semisimple
representation over a finite extension of $\mathbb F_p(t)$ and
complete at a place over the pole of $t$. Again $a$ is not
integral. Thus every nonempty fiber of $S$ in positive characteristic
has dimension zero. For each minimal prime $\mathfrak p$ of $A$
with $\mathfrak p\cap\Z=(p)$, the domain $A/\mathfrak p$ is a finite field.

\smallskip\noindent
\emph{Finiteness and lattices.}
The reduced ring $A_{\red}$ embeds in a finite product of number
rings and finite fields. It is therefore a finite $\Z$-module.
For each algebra generator of $A$ a monic integral polynomial
vanishes on its reduction. A power of that polynomial annihilates
the generator in $A$. Finite type now implies finiteness, including
any nilpotent structure.

Every complex point thus comes from $\overline\Q$, and
Lemma~\ref{lem:quotient} gives a semisimple model over a number
field $F$. At each finite place $v$ choose a stable local lattice
$L_v$, taking $\OO_{F_v}^r$ wherever the generators and their
inverses have integral entries. There are only finitely many
exceptions. The submodule
\[
          L=\{x\in F^r\mid x\in L_v\text{ for all finite }v\}
\]
is stable and lies between $d\OO_F^r$ and $d^{-1}\OO_F^r$ for
some nonzero $d\in\OO_F$. Hence it is a full lattice. By the
structure theorem for modules over a Dedekind domain it is a
sum of a free module and an ideal $I$. If $I^m=(b)$, adjoining an
$m$th root of $b$ makes $I$ principal by unique factorization of
ideals. Thus one may also obtain a free invariant lattice.
\end{proof}

\begin{corollary}\label{cor:positive}
Under the hypothesis of Proposition~\ref{prop:criterion}, over
any field of positive characteristic every rank-$r$ representation
whose geometric semisimplification belongs to $S$ has finite image.
In particular this holds for all representations of $\Lambda$ in
Theorem~\ref{thm:mod} and for surface representations with
finite-orbit semisimplification in Theorem~\ref{thm:surface}.
\end{corollary}

\begin{proof}
After extending scalars to an algebraic closure, the point of the
finite scheme in characteristic $p$ comes from
$\overline{\mathbb F}_p$. Its semisimple representation can be
defined over a finite field, hence has finite image. On the
finite-index kernel of this semisimplification the original
matrices are upper unitriangular in a suitable basis. That kernel
is finitely generated. Each entry of a product of its generators
and their inverses belongs to the $\mathbb F_p$-span of monomials
of degree at most $r-1$ in the finitely many off-diagonal entries,
by strict upper triangularity. This span is finite.
\end{proof}

%% file: local.tex
\section{Local boundedness and the Birman sequence}\label{sec:local}

We now prove the local hypothesis in Proposition~\ref{prop:criterion}
for the two schemes of interest. Throughout this section we assume
Theorem~\ref{thm:geometry}. We use the full space of non-archimedean
norms, so that the scalar part of monodromy is detected.

\subsection{Boundary monodromy and spectral forms}

A finite-index subgroup of $\PMod_{g,m}$ contained in a principal
symplectic level of order $\ell\geq3$ is the fundamental group of
a smooth quasiprojective finite \'etale cover $U$ of that level of
$\M_{g,m}$. This follows from the contractibility of Teichm\"uller
space and the Riemann existence theorem. We shall use the following
version of the multitwist argument of Aramayona and Souto
\cite[Proposition~2.4]{AS}.

\begin{lemma}\label{lem:meridian}
For $g\geq4$ every finite-dimensional linear representation of
$\pi_1(U)$ over any field has quasi-unipotent local monodromy at
each component of the boundary of a smooth projective normal
crossings compactification.
\end{lemma}

\begin{proof}
Induce the representation to $\PMod_{g,m}$. Upon restriction
the original representation is a direct summand corresponding to
the identity coset. We may extend the coefficient field to its
algebraic closure.

For an essential simple closed curve $c$, cut along $c$ and choose
a connected component of genus at least two adjacent to the cut.
Such a component exists also for a nonseparating curve. Its pure
mapping class group with boundary fixed pointwise maps by gluing
to the centralizer of $T_c$. A boundary twist maps to $T_c$ up to
inversion. This group has finite abelianization
\cite[Theorem~5.1]{Korkmaz}. On a generalized eigenspace of $T_c$
of dimension $d$ and eigenvalue $\lambda$, the determinant is a
character of the component group just described. Hence
$\lambda^d$ has finite order. Thus every twist is quasi-unipotent.
Commuting twists can be simultaneously triangularized, so every
multitwist is quasi-unipotent as well.

Restrict the family to a punctured transversal disk at a general
point of a boundary component. Stable reduction after a finite
base change gives node equations $x_jy_j=t^{m_j}$. Consequently
a positive power of the meridian is a product of powers of twists
about the disjoint vanishing curves. This proves the lemma.
\end{proof}

Let $K$ be a non-archimedean local field as in Section~\ref{sec:arith}.
We recall the precise input from Bakker, Brunebarbe and Tsimerman
\cite[Sections~10.1, 10.7, 10.9 and 11.1]{BBT}. For a semisimple
$\overline K$-local system $V$ of rank $d$ on a smooth complex
quasiprojective variety $U$ with quasi-unipotent local monodromy,
choose a model over a finite extension $L/K$. On this model there
is a pluriharmonic norm of finite energy. Its characteristic
polynomial is
\begin{equation}\label{eq:poly}
 P_V(T)=T^d+c_1T^{d-1}+\cdots+c_d,\qquad
 c_j\in H^0(U,\Sym^j\Omega^1_U).
\end{equation}
The coefficients are complex symmetric differentials, also when
the coefficient field of $V$ has positive characteristic. Locally
on the regular set the factors come from the differentials of the
logarithms of the norms of a flat orthogonal basis.

\begin{lemma}\label{lem:spectrum}
The roots of \eqref{eq:poly} on a finite splitting cover are
admissible. If $a\colon F\to U$ is a morphism from a smooth
connected variety and $a^*P_V(T)=T^d$, then the monodromy of
$a^*V$ is bounded.
\end{lemma}

\begin{proof}
Existence and the logarithmic extension of the coefficients follow
from \cite[Theorem~10.26 and Proposition~10.40]{BBT}. In particular
the coefficients are algebraic by GAGA on a log smooth projective
compactification. The spectral cover and extension of its roots as
holomorphic one-forms on a smooth projective model are supplied by
\cite[Lemma~10.41, Definition~11.3 and Corollary~11.5]{BBT}.
If $v$ is a local vector field on $U$, the contraction of a root
with $v$ satisfies the monic polynomial obtained by replacing each
$c_j$ with $c_j(v,\ldots,v)$. Thus the coefficients of the roots
in the original frame are regular on the finite normalization.

Lift $a$ to a map of universal covers. By
\cite[Lemma~11.2]{BBT}, the equivariant map from the universal
cover of $U$ to the space of norms is constant on this lift when
the pulled-back coefficients vanish. Equivariance shows that
$\pi_1(F)$ preserves the resulting norm. Its stabilizer in
$\GL_d(L)$ is bounded.
\end{proof}

\subsection{Boundedness on the whole space and on one fiber}

We record two elementary facts. First, boundedness on a finite-index
subgroup implies boundedness on the group, by taking finitely many
translates. Second, for a finitely generated group, boundedness of
all geometric composition factors implies boundedness of the
representation. Pass to a finite extension defining a composition
series. In an extension choose stable lattices in the subspace and
the quotient, and a linear splitting. Multiplying the lifted
quotient lattice by a sufficiently high power of a uniformizer
makes the off-diagonal block of each generator and its inverse
take that lattice into the subspace lattice. Their sum is stable.
Induction proves the assertion. These facts apply also to the
restrictions of a filtration to a finitely generated subgroup.

\begin{proposition}\label{prop:local}
Let $K$ be as above.
\begin{enumerate}
\item If $g\geq5$ then every finite-dimensional $K$-representation
of a finite-index subgroup of $\Mod_{g,n}$ has bounded image.
\item Let $g\geq4$ and let $H$ be the inverse image of a finite-index
subgroup of $\PMod_{g,n}$ in \eqref{eq:birman}. For every
finite-dimensional $K$-representation of $H$, the image of
$\Pi_{g,n}$ is bounded.
\end{enumerate}
\end{proposition}

\begin{proof}
For the first assertion intersect the subgroup with a fine pure
level. On the resulting smooth cover $U$ take geometric composition
factors, defined over a common finite extension. By
Lemmas~\ref{lem:meridian} and \ref{lem:spectrum} their spectral roots
are admissible, since the cover is \'etale over the smooth moduli
stack. Theorem~\ref{thm:geometry}(\ref{part:global}) makes all these
roots zero. Apply Lemma~\ref{lem:spectrum} to the identity of $U$
and use the two elementary facts above.

For the second assertion intersect the \emph{quotient} in
\eqref{eq:birman} with a fine level, and take its full inverse
image. This retains the whole surface group. The smooth variety $U$
realizing the inverse image is the total space of the universal
punctured curve over the chosen cover of $\M_{g,n}$. Again take
geometric composition factors there. Theorem~\ref{thm:geometry}(\ref{part:vertical})
makes their spectral roots vanish along the
fibers. In particular the restriction of each polynomial to a
smooth punctured fiber $F$ is a pure power of $T$. By
Lemma~\ref{lem:spectrum} the action of $\pi_1(F)=\Pi_{g,n}$ on
every factor is bounded. The filtration argument on $\Pi_{g,n}$
finishes the proof.
\end{proof}

\subsection{Removing the projective ambiguity}

\begin{lemma}\label{lem:det}
A one-dimensional representation of $\Pi_{g,n}$ over any field
with finite mapping class group orbit has finite order for $g\geq2$.
\end{lemma}

\begin{proof}
Let $\delta$ be such a representation. For a nonseparating simple
curve $a$ choose $b$ meeting $a$ once. Some power $T_a^m$, $m>0$,
fixes $\delta$. Since $[b]$ is sent to $[b]\pm m[a]$ in homology,
$\delta(a)^m=1$. Nonseparating curves generate the homology of
the punctured surface. Indeed, besides the handle generators each
peripheral class is, up to sign, the difference of a handle class
and its embedded band sum with the peripheral circle. The band sum
is nonseparating since it still meets a dual curve once. This gives
a finite set of generators with torsion values.
\end{proof}

\begin{proposition}\label{prop:surface-bounded}
For $g\geq4$ a representation of $\Pi_{g,n}$ over $K$ whose
geometric semisimplification has finite mapping class group orbit
has bounded image.
\end{proposition}

\begin{proof}
A finite-index subgroup fixing the semisimplification permutes its
finitely many simple isomorphism classes. Pass to the kernel of this
permutation action and intersect with $\PMod_{g,n}$. By the
filtration argument it suffices to consider an absolutely irreducible
factor $\rho\colon\Pi_{g,n}\to\GL_r(K)$ after a finite extension.
Let $\Gamma$ be the subgroup just obtained and $H$ its full inverse
image in \eqref{eq:birman}.

For $h\in H$ choose an intertwiner
\[
         A_h\rho(x)A_h^{-1}=\rho(hxh^{-1})
                     \qquad(x\in\Pi_{g,n}).
\]
The linear equations for $A_h$ over $K$ have a one-dimensional
solution space after scalar extension, by Schur's lemma. Any
nonzero $K$-solution is therefore invertible. Uniqueness up to
scalars gives a homomorphism $h\mapsto[A_h]$ to $\PGL_r(K)$
restricting to the projectivization of $\rho$. Thus
$h\mapsto\Ad(A_h)$ is a linear representation of $H$ on
$\End(K^r)$. Proposition~\ref{prop:local}(2) makes
$\Ad\rho(\Pi_{g,n})$ bounded, including in positive characteristic,
where the adjoint representation may fail to be semisimple.

For $x\in\Pi_{g,n}$ write $\lambda_i$ for the eigenvalues of
$\rho(x)$ with multiplicities. All quotients $\lambda_i/\lambda_j$
are eigenvalues of $\Ad\rho(x)$, hence have absolute value one
by boundedness of the positive and negative powers. Since
$\det\rho$ has finite order by Lemma~\ref{lem:det}, the identity
\[
             \lambda_i^r=\det\rho(x)\prod_{j=1}^r
                                    \frac{\lambda_i}{\lambda_j}
\]
shows that $|\lambda_i|=1$. In particular every trace belongs to
$\OO_K$.

For uniform boundedness choose $r^2$ matrices $X_i$ among the
$\rho(x)$ forming a basis of $M_r(K)$, by absolute irreducibility
and Burnside's theorem. The trace pairing on the full matrix
algebra is nondegenerate in every characteristic. Thus
\[
 \{Y\in M_r(K)\mid \Tr(YX_i)\in\OO_K\text{ for all }i\}
\]
is a lattice. It contains every $\rho(x)$ since each
$\rho(x)X_i$ is another group element in the image. This bounds
the matrices and their inverses simultaneously.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:surface} and \ref{thm:mod}
assuming Theorem~\ref{thm:geometry}]
Apply Proposition~\ref{prop:criterion} to the fixed scheme using
Proposition~\ref{prop:surface-bounded}, and to the character scheme
of $\Lambda$ using Proposition~\ref{prop:local}(1).
\end{proof}

%% file: forms.tex
\section{Multivalued forms and their degrees on curves}\label{sec:forms}

We develop the two operations on admissible forms used below.
A trace taken near a compact subvariety separates different
values above the boundary. A degree obtained by summing squares
detects vanishing on complete curves, including curves contained
in the branch locus.

\subsection{The finite model}

Let $X$ be smooth and proper over $\C$, let $D$ be a normal
crossings divisor and set $U=X\setminus D$. We use this setting
for the smooth Deligne--Mumford stacks $\overline\M_{g,m}$ of
stable pointed curves. Local calculations take place on smooth
uniformizing charts. Cohomology is ordinary cohomology with real
or complex coefficients. For a finite group quotient we use the
invariant cohomology, so finite stabilizers cause no ambiguity in
the calculations. We take divisor classes on the stack.

Start with an admissible form on a finite \'etale level of $U$.
Pass to a common finite Galois extension of $\C(U)$ containing its
field of definition and the field of a fine level. Write
$p\colon Y\to X$ for the finite normalization and $G$ for its
Galois group. We use the Galois-invariant multiset
$\mathcal B$ of conjugate forms, with repetitions allowed.
Regularity of the original coefficients persists under this
operation because the levels are \'etale over $U$. Holomorphicity
on a projective model persists by resolving the graph of the
rational map to the original model. Every such form is closed.

We give some details of the chart convention. Over an \'etale
chart of $X$ we take the normalizations in all factors of the
induced generic finite algebra. The group permutes these factors
and the quotient is the given chart, by normality. The forms are
holomorphic on resolutions of these normalizations. Indeed the
rational map to the given smooth projective model can first be
resolved, and holomorphic one-forms descend through a proper
birational morphism to a smooth target by extension across
codimension two. These constructions are compatible under
\'etale change of chart. In the moduli spaces used as ambient
spaces below the generic stabilizer is trivial.

\begin{lemma}[Boundary coefficients]\label{lem:boundary}
In a chart with boundary $s_1\cdots s_b=0$, write a branch
$\beta\in\mathcal B$ as
\begin{equation}\label{eq:log}
 \beta=\sum_{j=1}^b b_j\,\dd\log s_j+\sum_k c_k\,\dd w_k.
\end{equation}
All coefficients are holomorphic on the finite normal model, and
$b_j$ vanishes on the reduced inverse image of $s_j=0$.
\end{lemma}

\begin{proof}
Normality reduces regularity to the generic points of divisors.
In the interior it is part of admissibility. A divisor over the
boundary dominates one boundary component by finiteness. At a
general point over $s_j=0$ the map is \'etale in the tangential
parameters and has $s_j=v^e$ after absorbing a unit. The coefficient
of $\dd v$ is $e b_j/v$. Holomorphicity on a resolution gives
regularity of the other coefficients and vanishing of $b_j$ there.
The reduced inverse image of $s_j=0$ is the union of these divisors.
\end{proof}

On a stratum with persistent equations $s_j=0$ we delete their
logarithmic terms and restrict the remaining expression. This
\emph{tangential restriction} is intrinsic since replacing $s_j$
by a unit times $s_j$ adds a term with vanishing coefficient.
We may therefore evaluate a boundary tangent vector in the
original frame at any point upstairs, without lifting the vector
through the finite morphism.

\begin{lemma}\label{lem:goingdown}
For a smooth irreducible locally closed subspace $S$ of a chart of
$X$, every component of $(p^{-1}S)_{\red}$ dominates $S$. The same
holds locally in the analytic topology.
\end{lemma}

\begin{proof}
In a finite extension of domains $R\subset A$ with $R$ normal,
going-down shows that a prime minimal over $\mathfrak p A$
contracts to $\mathfrak p$. Apply this to the defining prime of
$S$, also in local analytic rings. In particular each point above
the intersection of two branches can be approached above either
specified branch.
\end{proof}

\begin{lemma}[Trace near a compact set]\label{lem:trace}
Work on a smooth level chart or a smooth partial compactification
with a single smooth boundary divisor. Let $T$ be a compact
connected complex submanifold of that divisor and $v$ a
holomorphic section of the tangent bundle of the boundary divisor
restricted to $T$. For each
connected component $E$ of $(p^{-1}T)_{\red}$, the function
$\beta(v)$ on $E$ has a constant value $c_E$. There is a closed
holomorphic one-form $\theta$ on a neighborhood of the whole of
$T$ with $\theta(v)|_T=d_E c_E$ for a positive integer $d_E$.
\end{lemma}

\begin{proof}
The contraction is holomorphic by Lemma~\ref{lem:boundary}, hence
constant on each compact connected reduced component. Choose
disjoint open neighborhoods of the finitely many components.
The complement of their union has closed image under the finite
map. Removing this image and shrinking around $T$ gives a connected
neighborhood whose inverse image splits into open and closed
pieces. Trace $\beta$ over the piece containing $E$, of generic
degree $d_E$. In a boundary frame the result is
\[
       \theta=\Tr(b)\,\dd\log s+\sum_k\Tr(c_k)\,\dd w_k.
\]
Normality makes all traced coefficients holomorphic. As unramified
values approach the boundary every value of $b$ tends to zero, by
properness and Lemma~\ref{lem:boundary}. Hence $\Tr(b)$ is divisible
by $s$, and $\theta$ is an ordinary holomorphic form. It is closed
by the trace formula away from the branch locus. Extending $v$
locally tangent to the divisor, all $d_E$ contractions in the
trace tend to $c_E$ above $T$. The formula follows. Tracing one
piece at a time prevents cancellation between different constants.
\end{proof}

\subsection{Specialization and the degree of a system}

\begin{lemma}[Local primitives]\label{lem:primitive}
Each $\beta$ has local holomorphic primitives on $Y$, in the sense
that their pullbacks to a resolution are primitives of the
extended form. Their differences on overlaps are locally constant.
The differential of a primitive restricted to a stratum agrees
with the tangential restriction on its finite cover.
\end{lemma}

\begin{proof}
Work over a chart. Let $\mu\colon Z\to Y$ be a resolution with
normal crossings inverse boundary and write $\widetilde\beta$
for the holomorphic form on $Z$. In local coordinates on $Z$,
write $\mu^*p^*s_j=u\prod t_l^{e_l}$ with $u$ a unit. Then
\begin{equation}\label{eq:resolved}
 \mu^*(b_j\,\dd\log s_j)=
 (\mu^* b_j)\dd\log u+
 \sum_{e_l>0} e_l\,\frac{\mu^*b_j}{t_l}\dd t_l ,
\end{equation}
where pullbacks of base coordinates are implicit. Each quotient
is regular by Lemma~\ref{lem:boundary}. On a stratum over $s_j=0$
the unit term vanishes, and each summand vanishes since $t_l$
is either identically zero there or generically nonzero there.
This proves the tangential restriction rule on $Z$.

Fix $y\in Y$. On each smooth stratum of the compact fiber
$\mu^{-1}(y)$, refined by the normal crossings strata, the form
$\widetilde\beta$ vanishes. Indeed, the remaining terms in
\eqref{eq:log} are differentials of constant coordinates on that
fiber, multiplied by regular functions. Triangulate the fiber
compatibly with this stratification. Integration on the edges
shows that the restriction of $[\widetilde\beta]$ to
$H^1(\mu^{-1}(y),\C)$ is zero. By proper base change this group is
\[
       (R^1\mu_*\C)_y
        =\underset{W\ni y}{\operatorname{colim}}\,
                       H^1(\mu^{-1}(W),\C).
\]
On a sufficiently small such inverse image the form has zero
periods. Its holomorphic primitive descends by
$\mu_*\OO_Z=\OO_Y$ and connectedness of the fibers. Uniqueness up
to locally constant functions follows on the smooth dense locus
and then by continuity. To compare on any specified subspace
upstairs, lift it generically to $Z$ after a generically finite
base change. Equation~\eqref{eq:resolved} proves the asserted
identity there, and pullback of rational differentials is
injective in characteristic zero.
\end{proof}

\begin{corollary}\label{prop:boundary-specialization}
On an ordered smooth clutching stratum, or on the subspace obtained
by fixing some component factors, each tangential restriction is
admissible on the normalization of each dominating component of the
finite base change. The same restriction rule applies to a smooth
subspace of the interior, even if it lies in the branch locus.
\end{corollary}

\begin{proof}
Use fine levels on the factors. Formula~\eqref{eq:log} gives
regular coefficients in the original tangential frame, by the
chain rule. The clutching map extends to the product of the proper
stable compactifications. Take the closure of the chosen finite
component over this product, normalize and resolve projectively.
The local primitives pull back to holomorphic functions there,
whose differentials agree on overlaps by Lemma~\ref{lem:primitive}.
They give the desired extension. For an interior restriction the
same argument uses a compactification resolving the graph of the
map to $X$. If a finite cover is needed to lift a map to a stack
chart, holomorphicity descends to the original smooth model.
Indeed a pole at a generic divisor persists under finite ramification,
as is seen in a parameter $s=v^e$.
\end{proof}

\begin{proposition}[Degree formula]\label{prop:degree}
There is a class $D_{\mathcal B}\in H^2(X,\mathbb R)$ with the
following property. Let $a\colon B\to X$ be a map from a smooth
complete connected curve. After a finite surjective map
$\tau\colon B'\to B$ of smooth complete curves, choose a lift
$b\colon B'\to Y$ of $a\circ\tau$. Then
\begin{equation}\label{eq:degree}
 \deg(\tau)\,\langle a^*D_{\mathcal B},[B]\rangle
       =\sum_{\beta\in\mathcal B}
             \int_{B'} i\,\beta_b\wedge\overline{\beta_b},
\end{equation}
where $\beta_b$ is the holomorphic differential of the pulled-back
local primitives. In particular, the degree is nonnegative, and it
is zero if all tangential evaluations along the generic part of the
curve vanish.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:primitive} the local primitives define a section
of $\OO_Y/\C$ on the analytic stack, compatible with chart changes.
The connecting map for the sequence
\[
       0\longrightarrow\C\longrightarrow\OO_Y
        \longrightarrow\OO_Y/\C\longrightarrow0
\]
gives a class $u_\beta\in H^1(Y,\C)$. We take the sign convention
giving the de Rham class of the differential on smooth pullbacks.
Set
\[
            E=\sum_{\beta\in\mathcal B}
                 i\,u_\beta\smile\overline{u_\beta}.
\]
This is a real $G$-invariant class. Pullback gives
$H^2(X,\mathbb R)\simeq H^2(Y,\mathbb R)^G$. Indeed, $p$ is
finite and representable, so $R^j p_*\mathbb R=0$ for $j>0$ by
proper base change. The group acts transitively on every
geometric fiber of the Galois normalization, and
$(p_*\mathbb R)^G=\mathbb R$. Taking invariants is a direct
summand via averaging. These statements can all be checked over
the smooth charts of $X$. Let $D_{\mathcal B}$ be the class
pulling back to $E$.

A lift as in the statement exists by normalizing a component of
the finite base change dominating $B$. Pulling back $E$ and
integrating gives \eqref{eq:degree}. On a curve a holomorphic
one-form has positive squared norm integral unless it is zero.
By Lemma~\ref{lem:primitive}, vanishing along the generic part
of the curve suffices, including when the entire curve lies in
the boundary or the discriminant.
\end{proof}

%% file: separation.tex
\section{Vanishing along the universal curve}\label{sec:separation}

We prove Theorem~\ref{thm:geometry}(\ref{part:vertical}) for all
$n$ at once. Set $X=\overline\M_{g,n+1}$ and use the universal
stable curve
\[
          \bar f\colon X\longrightarrow\overline\M_{g,n}.
\]
The last point, denoted by $z$, will be called the spatial point.
The fiber of $\bar f$ is the underlying complete stable curve.
When $z$ is at a node or at an old marking, the corresponding
point of $X$ is obtained by inserting a three-pointed rational
component. On the smooth interior the old sections are deleted.
We use the standard deformation and level descriptions in
\cite[Chapters~XI--XIII and XVI]{ACG}.

\subsection{The separating boundary and the first-order calculation}

Fix $g_L,g_R\geq2$ with $g_L+g_R=g$. Consider the pointed stable
curve
\[
      C_0=C_L\cup_{p=q}C_R,\qquad d_1,\ldots,d_n\in C_L\setminus\{p\},
\]
where $C_L,C_R$ are smooth and the old marks $d_i$ are distinct.
Work locally along the single separating-node stratum with full
symplectic level $\ell\geq3$. The level is unramified across this
stratum since the vanishing twist acts trivially on homology.
Fix an ordered orthogonal decomposition of the level module
corresponding to the two components. Normalization and clutching
identify this part of the level stratum with the product of the
pointed component levels. Indeed, the level restricts to the
two homology summands and these restrictions recover it. The
ordering excludes interchange of components even for equal genera.
Serre's congruence lemma and faithfulness of the action of curve
automorphisms on homology remove the remaining stabilizers.
We use this level to embed complete parameter spaces in smooth
charts. All further ramification of the forms is allowed on the
finite normalization over that level.

Choose branch coordinates $x=z_L-\xi$ and $y=z_R-\eta$, centered
at $\xi=z_L(p)$ and $\eta=z_R(q)$. Here $z_L,z_R$ are coordinates
on the underlying component curves independent of the two moving
centers. Plumbing gives the local equation $xy=s$ over a smoothing
disk. Indeed deformations of the pointed normalization account for
the kernel of the local smoothing map on first-order deformations,
and the $s$-direction maps to a basis of $T_pC_L\otimes T_qC_R$.
The deformation space is smooth, so these give local coordinates
together with the remaining pointed component parameters. In the
total space we eliminate $s$. The boundary at the node has equation
$xy=0$. Away from the node it has equation $s=0$, with the extra
axis $z-d_i=0$ near each old section.

Keep $z$ on either exterior, away from the node and all old marks.
Take two coordinates $z_i,z_j$ on $C_L$, with $z_j=\phi(z_i)$.
Centering at $p$ gives
\[
  x_j=a x_i+b x_i^2+O(x_i^3),\qquad
  a=\phi'(z_i(p)),\qquad b=\tfrac12\phi''(z_i(p)).
\]
Let $n_i,n_j$ be the respective smoothing velocities for
$x_i y=s_i$, $x_j y=s_j$ with exteriors fixed. Let $v_q$ move
only the center $\eta$ with unit speed, keeping the spatial point
fixed in its component. We claim that
\begin{equation}\label{eq:normaltransition}
                         n_i=a n_j+\frac ba v_q.
\end{equation}
In the first family put $s_i=\varepsilon$, $\varepsilon^2=0$.
On the node chart take $y_j=y\,a x_i/x_j$. This is an invertible
coordinate change and $x_j y_j=a\varepsilon$. On the right overlap
$y$ is a unit and
\[
       y_j=y-\frac ba\varepsilon
            =z_R-\left(\eta+\frac ba\varepsilon\right).
\]
Thus it glues to the identity on the right exterior when the new
center is $\eta+(b/a)\varepsilon$. On the left exterior the
coordinate change describes the same curve. This proves
\eqref{eq:normaltransition}, including the condition on $z$ and
the old marks. Compare \cite[Example~2.4 and Section~4]{Polishchuk}.

Let $T$ be a smooth connected complete curve in this boundary
with component curves fixed, $q$ fixed and $p\colon T\to C_L$
nonconstant. Markings on the left, including $z$ if it is there,
may move with $p$, always avoiding collisions. Right-hand data
are fixed. The vector $v_q$ is a holomorphic boundary tangent
field along $T$.

\begin{lemma}\label{lem:attachment}
On every point of the finite inverse image of $T$ one has
$\beta(v_q)=0$.
\end{lemma}

\begin{proof}
Fix a connected component above $T$ and let $c=c_E$, $k=d_E$ and $\lambda=\theta$
be as in Lemma~\ref{lem:trace}. For each coordinate $z_i$ on $C_L$,
use $x_i=z_i-z_i(p)$ to plumb at $p$ and set
$h_i=\lambda(n_i)|_T$. These choices are local along $T$.
We can always shrink the plumbing disks to avoid the spatial point.
On an overlap with $z_j=\phi(z_i)$,
equation~\eqref{eq:normaltransition} gives
\[
 h_i=a h_j+\frac ba kc,\qquad
 a=\phi'(z_i(p)),\qquad b=\tfrac12\phi''(z_i(p)).
\]
Since $\dd z_j|_p=a\,\dd z_i|_p$, this becomes
\[
 h_i\,\dd z_i|_p-h_j\,\dd z_j|_p
     =\frac{kc}{2}\,p^*(\dd\log\phi').
\]
Here the differentials first denote local sections of $p^*K_{C_L}$.
After applying $\dd p\colon p^*K_{C_L}\to K_T$, the left side is a
\v{C}ech coboundary. The right side represents $kc/2$ times the
first Chern class of $p^*K_{C_L}$ in $H^1(T,K_T)$, up to the
usual nonzero normalization factor. Since
\[
 \deg p^*K_{C_L}=\deg(p)(2g_L-2)>0 ,
\]
we obtain $c=0$. This works for each connected component and allows
ramification of $p$.
\end{proof}

\subsection{Complete curves of configurations}

We need such complete curves through sufficiently many choices
of the markings. In each genus $h\geq2$ choose a smooth curve
with a finite map to an elliptic curve $E$. For example, a line
bundle of degree $h-1$ on $E$ has base-point-free square. A
general section of the square has $2h-2$ simple zeros, so the
associated double cover is smooth, connected and of genus $h$ by
Riemann--Hurwitz.

\begin{lemma}\label{lem:config}
Let $C$ be a smooth projective curve admitting a finite map $f:C\to E$
to an elliptic curve. For every $m\ge0$, a dense open subset of the
space of ordered configurations $(p,w_1,\ldots,w_m)$ of distinct
points of $C$ is covered by smooth embedded complete curves $T$ for
which the projection $p:T\to C$ is finite and surjective.
\end{lemma}

\begin{proof}
For $m=0$, take $T=C$. For $m>0$, put $a_0=0$, choose
$\boldsymbol a=(a_1,\ldots,a_m)\in E^m$, and set
\[
 T_{\boldsymbol a}=\bigl\{(p,w_1,\ldots,w_m)\in C^{m+1}
       \mid f(w_i)=f(p)+a_i\text{ for }1\le i\le m\bigr\}.
\]
For $0\leq i\leq m$, define
$f_i\colon C\to E$ by $f_i(x)=f(x)-a_i$. The common
elliptic coordinate on the fiber product is
$t=f_0(p)=f_i(w_i)$. Thus $T_{\boldsymbol a}$ is the
fiber product of $f_0,\ldots,f_m$ over $E$. The curve
$T_{\boldsymbol a}$ is projective, and the projection
$T_{\boldsymbol a}\to C$ to the first factor is finite flat,
since a finite map between smooth
curves is flat. Require $0,a_1,\ldots,a_m$ to be pairwise
distinct. If two points of a configuration coincided on $C$,
their images under $f$ would coincide, contradicting the chosen
translations. Thus every point of $T_{\boldsymbol a}$ is a
configuration of pairwise distinct points.

Write $B_f\subset E$ for the branch values of $f$.
We may also require the sets $B_f-a_i$, for $0\le i\le m$, to be
pairwise disjoint. The forbidden differences belong to the finite
set $B_f-B_f$, so these requirements define a dense open subset
$\Omega\subset E^m$. At any point of $T_{\boldsymbol a}$,
at most one translated map from a factor $C$ to $E$ is ramified.
If all the translated maps are
unramified, $t$ is a local coordinate on the fiber product. If
one is ramified, a local coordinate on that factor is a local
coordinate on the fiber product, because the other factors are
locally determined by $t$. This proves smoothness, including
above the branch values of $f$.

Write $T_{\boldsymbol a}=\bigsqcup_\ell T_{\boldsymbol a,\ell}$
for its connected components. Each $T_{\boldsymbol a,\ell}$
is a smooth embedded complete curve. The first projection
restricts to a finite map
$p_\ell\colon T_{\boldsymbol a,\ell}\to C$. Since
$\dim T_{\boldsymbol a,\ell}=1$ and each fiber of $p_\ell$
is finite, $p_\ell$ is nonconstant and hence surjective.
Finally, the difference map
\[
 \delta_f:C^{m+1}\longrightarrow E^m,\qquad
 (p,w_1,\ldots,w_m)\longmapsto
 (f(w_1)-f(p),\ldots,f(w_m)-f(p))
\]
is surjective. Indeed, after choosing $p$, surjectivity of $f$
allows each $w_i$ to be chosen independently with the prescribed
image. The inverse image $\delta_f^{-1}(\Omega)$ is dense
in $C^{m+1}$ and consists of distinct-point
configurations. Every point of $\delta_f^{-1}(\Omega)$ lies
on some $T_{\boldsymbol a,\ell}$ with $\boldsymbol a\in\Omega$, proving
the asserted coverage.
\end{proof}

Choose both components with such maps. If $z$ is on the left,
the moving left configuration consists of $(p,d_1,\ldots,d_n,z)$.
If $z$ is on the right, use $(p,d_1,\ldots,d_n)$ and keep $z$
fixed. The curves of Lemma~\ref{lem:config} embed in the level
stratum because the underlying curves with level have no
automorphisms. Lemma~\ref{lem:attachment} gives
\begin{equation}\label{eq:attaching-zero}
                          \beta(v_q)=0
\end{equation}
on both sides for every branch. Indeed the equality holds first
over a dense open set of configurations, then everywhere away
from collisions by regularity and Lemma~\ref{lem:goingdown}.
Interchanging left and right, and keeping the old marks on their
original component, gives $\beta(v_p)=0$ as well.

\subsection{The two branches at the node}

Fix $p$ and the old marks. Vary $q$ in a coordinate disk $U\subset C_R$.
Use $\eta=z_R(q)$ and write $z_R$ also for the coordinate of a
variable spatial point on the right. In the node chart $xy=s$, Lemma~\ref{lem:boundary}
gives
\[
 \beta=A\,\dd\log x+B\,\dd\log y+H\,\dd\eta+\cdots,\qquad
 A|_{x=0}=B|_{y=0}=0.
\]
The coefficients are holomorphic on the same finite model. The
omitted differentials are those of the fixed parameters. The
coefficient $H$ is taken with $x,y$ fixed.

On the left branch $y=0$, $x\ne0$, moving $q$ with the spatial point
fixed keeps $x$ fixed. Thus $H=\beta(v_q)=0$ by
\eqref{eq:attaching-zero}. Every point over the node belongs to
the closure of a branch above this left component by going-down.
Consequently $H$ vanishes at every such point.

On the right branch $x=0$, $y\ne0$, fixing the spatial point gives
$\dd y=-\dd\eta$. Now \eqref{eq:attaching-zero} reads
\[
 0=H-B/y .
\]
The right spatial coefficient $B/y$ therefore extends as $H$ and
vanishes above $z_R=\eta$. On the two-dimensional family parametrized
by $(\eta,z_R)$ the tangential form off the diagonal is
\[
  (B/y)\,\dd y+H\,\dd\eta=H\,\dd z_R.
\]

Shrink $U$ so that the bidisk $Q=U\times U$ lies in this chart.
Let $\sigma\colon V\to Q$ be the normalization of any irreducible
component of the reduced inverse image of $Q$ on the right.
It is finite and surjective by going-down. Lemma~\ref{lem:primitive}
applied off the diagonal gives $\dd H\wedge\dd z_R=0$ on $V$
as a meromorphic identity. In particular, the calculation holds even
if the entire bidisk lies in the branch locus of the finite map.

Let $d$ be the generic degree of $\sigma$. The functions
\[
 P_j(\eta,z_R)=\Tr_\sigma(H^j),\qquad 1\leq j\leq d,
\]
are holomorphic on $Q$ by integrality and normality. On the unramified
locus each local value of $H$ is independent of $\eta$ with $z_R$
fixed. Hence $\partial_\eta P_j=0$ everywhere. As all values of
$H$ over the diagonal are zero, properness gives $P_j(z_R,z_R)=0$
by taking limits. Thus $P_j=0$ on $Q$ for every $j$. Newton's
identities give the characteristic polynomial $T^d$ for $H$ over
the generic point of $Q$, so $H=0$ on $V$.

For fixed $q$, each component over $C_R$ surjects onto $C_R$ and
therefore meets the disk just considered. The identity theorem
extends the spatial vanishing over that entire punctured component. Interchanging
the two sides proves spatial vanishing on both components of the
chosen nodal curve.

\subsection{From a nodal fiber to all smooth fibers}

\begin{proof}[Proof of Theorem~\ref{thm:geometry}(\ref{part:vertical})]
Include all conjugates of the given form and take the class
$D_{\mathcal B}$ of Proposition~\ref{prop:degree} on $X$.
The preceding calculation took place on one component level and
applies to every conjugate. Thus the degree of $D_{\mathcal B}$
on each of the two components of the chosen fiber is zero.
Indeed, lift the normalization of the component to the finite
model after a finite base change. The differential on the lifted
curve vanishes away from the node and the old sections, and
therefore everywhere by holomorphicity.

The pairing with the fiber cycle is constant under smoothing.
For example, take a transversal disk at this stable curve. In the
proper family over the disk the nearby fundamental class specializes
to the sum of the two component classes with multiplicity one.
This also follows by collapsing the vanishing circle in $xy=s$,
which maps each exterior with degree one. Over the connected
smooth pointed moduli space all complete fibers are homologous
by transport along paths. Hence the degree is zero on every
smooth complete fiber.

Apply \eqref{eq:degree} to a general such fiber. Each summand
vanishes separately. On a dense open set the finite map is
unramified, so this says exactly that the original spatial
coefficient is zero. That coefficient is regular in an interior
frame, so it vanishes on every sheet over the entire smooth
punctured universal curve.
\end{proof}

%% file: global.tex
\section{Vanishing on the moduli space}\label{sec:global}

We next study an admissible system $\mathcal B$ on the unpointed
space $\M_g$. We will use three complete curves on the stable
boundary to compute the part of $D_{\mathcal B}$ visible on the
interior. The last test requires the second jet of the plumbing
map. We first recall how to find complete curves in the interior,
both for the second-jet argument and for detecting a nonzero form.

\subsection{Complete curves in the interior}

\begin{lemma}\label{lem:completelefschetz}
For $h\geq3$ a connected full symplectic level $U=\M_h[\ell]$,
$\ell\geq3$, contains a smooth complete connected curve through
a general point with any prescribed tangent line there.
\end{lemma}

\begin{proof}
Take the closure of the smooth Jacobian locus in the Satake
compactification of the coarse moduli space of principally
polarized abelian varieties. Its normalization contains the
coarse $M_h$ as an open subvariety. Indeed the extended Torelli
map from $\overline M_h$ is proper and maps the boundary to
decomposable abelian varieties or to lower-dimensional Satake
strata. On the smooth locus it is finite and birational onto
its image by Torelli. See \cite[Section~11]{FL}.

On a separating divisor the extended map forgets the attaching
points, so its image has dimension at most $3h-5$ for an elliptic
tail and $3h-6$ otherwise. On the irreducible boundary only the
Jacobian of the normalization contributes, of moduli dimension
at most $3h-6$. Thus the complement of $M_h$ has codimension at
least two. Normalizing further in $\C(U)$ gives a normal projective
compactification with the same codimension bound, by finiteness.

Cut this compactification by $\dim U-1$ sufficiently ample general
hypersurfaces through the given point. Prescribe independent
linear parts with common kernel the given tangent line. High
powers of a very ample bundle separate the required jets and
have no other base points under these conditions. By Bertini and
the codimension bound the intersection is smooth and misses the
boundary. Take the component through the chosen point.
\end{proof}

\subsection{The elliptic direction and the Schwarzian obstruction}
\label{sec:elliptic-obstruction}

Our last boundary test will vary the complex structure of an
elliptic tail. A change of plumbing coordinate has no first-order
effect in that direction, because a translation of an elliptic
curve moves its attaching point without changing the pointed
isomorphism class. The second-order term measures a change of
elliptic modulus. We will compute that term and show that a
nonzero spectral evaluation would produce a holomorphic relative
projective structure on a nonisotrivial complete family of curves.

For the torsor of projective structures and its Hodge-theoretic
curvature, we use \cite[Section 2 and Theorem 4.4]{BCFP}.
We first derive the complete-family obstruction from that
curvature formula, and then compute the second-order plumbing
term that produces a relative projective connection.

We begin with the obstruction to such a relative structure. For
$h\geq3$, let $\mathcal P_h\to\M_h$ be the holomorphic torsor
of projective structures. Its fiber over a curve $C$ is an
affine space under $H^0(C,K_C^{\otimes2})$, so the modeling
bundle on $\M_h$ is $\Omega^1_{\M_h}$. All statements about
this torsor may be pulled back to a fine level.

\begin{proposition}[Relative projective structures on complete families]
\label{prop:no-relative-projective}
Let $\pi\colon P\to B$ be a smooth projective family of
connected genus-$h$ curves, where $h\geq3$ and $B$ is a
smooth connected complete curve. Suppose the classifying map
$m\colon B\to\M_h$ is nonconstant. Then $P/B$ admits no
holomorphic relative projective structure. Equivalently, the
torsor $m^*\mathcal P_h\to B$ has no holomorphic section.
\end{proposition}

\begin{proof}
Let $j_h\colon\M_h\to\mathcal A_h$ be the Torelli map and
let $\omega_{\mathrm S}$ be the Siegel form. Biswas, Colombo,
Frediani, and Pirola construct a smooth section
$\sigma_{\mathrm H}$ of $\mathcal P_h$ satisfying
\begin{equation}\label{eq:projective-torsor-curvature}
 \bar\partial\sigma_{\mathrm H}
      =c_h\,j_h^*\omega_{\mathrm S},\qquad c_h\ne0,
\end{equation}
where the torsor derivative is interpreted as a $(0,1)$-form
with values in $\Omega^1_{\M_h}$
\cite[Theorem 1.2, equivalently Theorem 4.4]{BCFP}.

Suppose $\sigma$ is a holomorphic section of $m^*\mathcal P_h$.
The difference
\[
 a=m^*\sigma_{\mathrm H}-\sigma
       \in C^\infty(B,m^*\Omega^1_{\M_h})
\]
is a well-defined smooth section of the modeling vector bundle.
Apply the holomorphic cotangent map
$\dd m\colon m^*\Omega^1_{\M_h}\to\Omega^1_B$, and put
$\eta=(\dd m)(a)$. Since $\bar\partial\sigma=0$,
\eqref{eq:projective-torsor-curvature} gives
\[
 \bar\partial\eta=c_h(j_h\circ m)^*\omega_{\mathrm S}.
\]
The form $\partial\eta$ has type $(2,0)$ on a curve and is
zero. Stokes' theorem therefore gives
\[
 0=\int_B\dd\eta
   =c_h\int_B(j_h\circ m)^*\omega_{\mathrm S}.
\]
The period map $j_h\circ m$ is nonconstant by Torelli.
The pullback of the positive Siegel form is nonnegative
on $B$ and strictly positive on a nonempty open subset.
Its integral is consequently positive, contradicting
$c_h\ne0$. This proves the proposition.
\end{proof}

Fix now a smooth elliptic curve $E$ with origin $0$ and a
nonzero invariant differential $\omega_E$. Choose an additive
coordinate $y$ at $0$ with $\omega_E=\dd y$. The choice of
$\omega_E$ fixes the scale of the tangent vector used below.

\begin{lemma}[The elliptic Schiffer direction]\label{lem:elliptic-schiffer}
The annular vector field $y^{-1}\partial_y$ represents a
nonzero class
\[
 v_E\in H^1(E,T_E(-0)).
\]
The class $v_E$ spans the tangent space to $\M_{1,1}$ at
$(E,0)$.
\end{lemma}

\begin{proof}
The quotient in
\[
 0\longrightarrow T_E(-0)\longrightarrow T_E
   \longrightarrow (i_0)_*T_0E\longrightarrow0
\]
is supported at $0$, where $i_0\colon\{0\}\hookrightarrow E$.
Evaluation of the invariant vector fields is an isomorphism
$H^0(E,T_E)\to T_0E$. The long exact sequence therefore
identifies
$H^1(E,T_E(-0))\xrightarrow{\sim}H^1(E,T_E)$.
Pair the image of the annular class with
$\omega_E^{\otimes2}=\dd y^2$ by Serre duality. Up to the
fixed nonzero normalization of that pairing, the result is
\[
 \operatorname{Res}_{y=0}
   \bigl((y^{-1}\partial_y)\mathbin{\lrcorner}\dd y^2\bigr)
       =\operatorname{Res}_{y=0}\frac{\dd y}{y}=1.
\]
Thus the class is nonzero. Both cohomology spaces have
dimension one, which proves the assertion.
\end{proof}

Let $g=h+1\geq4$. Denote by $\Delta_1^\circ$ the smooth
single-node elliptic-tail stratum in $\overline\M_g$.
The ordered clutching description is
\[
 \M_{h,1}\times\M_{1,1}\longrightarrow\Delta_1^\circ.
\]
Since $h\geq3$, the genera distinguish the two components.
On compatible full symplectic levels, the clutching description
is an isomorphism onto the corresponding boundary stratum.
Indeed an automorphism of a pointed elliptic curve acts
faithfully on its first homology, so Serre's lemma removes
the elliptic stabilizer at level $\ell\geq3$. The separating
twist has trivial homological action, so the level is
unramified in the smoothing parameter.

\begin{lemma}[Vanishing in the elliptic-modulus direction]
\label{lem:elliptic-variation}
Let $g=h+1\geq4$, and let $\beta$ be a branch of an admissible
system of multivalued one-forms on $\M_g$. Along
$\Delta_1^\circ$, the tangential specialization of $\beta$
annihilates the tangent direction that varies the elliptic
modulus and fixes the genus-$h$ pointed component.
\end{lemma}

\begin{proof}
We work on a fine ambient homology level and normalize that
level in a finite field extension carrying $\beta$. Denote
the finite normal model by $\nu\colon Z\to X$, where $X$
is the relevant smooth partial stable moduli space. The
logarithmic coefficient conclusion of
Lemma~\ref{lem:boundary} applies to $\beta$ on $Z$.

\smallskip\noindent
\emph{1. A trace near a complete surface.}
Choose a smooth connected complete curve $B$ in a fine level
of $\M_h$, with nonconstant classifying map
$m\colon B\to\M_h$. Such curves can be chosen through
general moduli points by the Satake compactification and
Bertini, as in Lemma~\ref{lem:completelefschetz}.
Let $\pi\colon P\to B$ be the pulled-back universal curve.
The surface $P$ is smooth, connected, and projective.
Fix $(E,0,\omega_E)$ as above and attach $E$ to the point
$p\in P_b$ parametrized by $P$. With compatible homology
levels this gives an embedding
\[
 \iota\colon P\hookrightarrow X,
 \qquad p\in P_b\longmapsto P_b\cup_{p=0}E.
\]
The vector $v_E$ of Lemma~\ref{lem:elliptic-schiffer}
defines a constant boundary tangent vector along $\iota(P)$.

Apply Lemma~\ref{lem:trace} with the compact parameter
space $T=\iota(P)$. Write
$K_1,\ldots,K_m$ for the connected components of
$(\nu^{-1}\iota(P))_{\red}$. The contraction
$\beta(v_E)$ is constant, say $c_\alpha$, on $K_\alpha$.
If $c_\alpha\ne0$, separate $K_\alpha$ from the other
components over a neighborhood $W$ of the whole surface
$\iota(P)$ and trace $\beta$ on that finite part.
The resulting ordinary holomorphic one-form $\theta$ on
$W$ satisfies
\begin{equation}\label{eq:elliptic-trace-value}
 \theta(v_E)|_{\iota(P)}=\kappa,
 \qquad \kappa=d_\alpha c_\alpha\ne0,
\end{equation}
where $d_\alpha$ is the generic degree of the selected part.
The form $\theta$ is closed, because its exterior derivative
is the trace of $\dd\beta=0$ on the dense unramified locus
and extends holomorphically to $W$. We will derive a
contradiction from \eqref{eq:elliptic-trace-value}.

\smallskip\noindent
\emph{2. The second-order change of plumbing chart.}
Cover $P$ by relative coordinate opens $U_i$ for
$\pi\colon P\to B$. Write $z_i$ for a fiber coordinate
and $b$ for a local coordinate on $B$. At a point
$p\in U_i\cap P_b$, put $x_i=z_i-z_i(p)$.
Using the fixed right coordinate $y$, plumb
\[
 x_i y=s_i
\]
with the two component exteriors fixed. Gluing the exteriors
to the node chart along the two annular overlaps gives
a holomorphic family of stable curves. Its classifying map
is $\Phi_i\colon U_i\times\Delta_{s_i}\to X$, after
shrinking $U_i$ and the disk. It suffices to use
these maps over $\OO_{U_i}[s_i]/(s_i^3)$.

On $U_i\cap U_j$, write $z_j=\phi(z_i,b)$ and expand
at $p$, with $b$ and $p$ held fixed,
\begin{equation}\label{eq:elliptic-left-jet}
 \begin{split}
 x_j&=A x_i+B_2x_i^2+C_3x_i^3+O(x_i^4),\\
 A&=\phi'(p),\qquad B_2=\tfrac12\phi''(p),
 \qquad C_3=\tfrac16\phi'''(p).
 \end{split}
\end{equation}
All derivatives in this formula are in the fiber coordinate.
Compare the $j$th family at $s_j=A s_i$ with the $i$th
family. On the node chart use the regular coordinate change
\[
 x_j=\phi(z_i(p)+x_i,b)-\phi(z_i(p),b),
 \qquad y_j=y\frac{A x_i}{x_j}.
\]
The quotient $A x_i/x_j$ is a holomorphic unit, and
$x_jy_j=A s_i=s_j$. On the punctured right disk,
substitution of $x_i=s_i/y$ gives
\begin{equation}\label{eq:elliptic-right-jet}
 y_j=y-\frac{B_2}{A}s_i+
       \left(\frac{B_2^2}{A^2}-\frac{C_3}{A}\right)
                        \frac{s_i^2}{y}
       \pmod {s_i^3}.
\end{equation}

Use translation by $-(B_2/A)s_i$ on the elliptic exterior.
Translation is a global automorphism of $E$, and in the
additive coordinate $y$ its expression has no quadratic
term. On the left exterior the coordinate change in
\eqref{eq:elliptic-left-jet} is the change between two
coordinates on the same curve $P_b$. These exterior maps
and the node map agree to first order. Their remaining
right-annulus discrepancy is
\begin{equation}\label{eq:elliptic-schwarzian-cocycle}
 -\frac16\{\phi,z_i\}\,s_i^2y^{-1}\partial_y,
 \qquad
 \{\phi,z_i\}=
   \frac{\phi'''}{\phi'}-\frac32
                   \left(\frac{\phi''}{\phi'}\right)^2.
\end{equation}
This follows by substituting $B_2$ and $C_3$ in
\eqref{eq:elliptic-right-jet}.

The two lifts agree over $\OO[s_i]/(s_i^2)$. Stable
curves have no infinitesimal automorphisms, so this
first-order identification gives equality of the
first-order maps to the fine moduli chart. Their
difference over the square-zero ideal $(s_i^2)/(s_i^3)$
is therefore a tangent vector to the stable moduli space.
The node equations have already been identified, so this
vector has zero smoothing component. Its left normalization
component is zero, while its right component is the \v{C}ech
class in \eqref{eq:elliptic-schwarzian-cocycle}. By
Lemma~\ref{lem:elliptic-schiffer}, the difference is
\[
 \varepsilon\frac16\{\phi,z_i\}v_E\,s_i^2,
 \qquad \varepsilon\in\{1,-1\},
\]
with one fixed sign determined by the order of comparison.
Both families are compared at the same point $(b,p)$,
so the dependence of $\phi$ on $b$ introduces no base
derivative in this calculation.

\smallskip\noindent
\emph{3. A relative projective connection.}
On a small ambient open in $W$, choose a holomorphic
primitive $F$ of $\theta$. Let $H_i$ be the coefficient
of $s_i^2$ in $F\circ\Phi_i$. The function $H_i$ is
holomorphic on $U_i$ and is independent of the additive
constant in $F$. These local definitions therefore agree
when a coordinate open $U_i$ is subdivided or a different
primitive is used.

On $U_i\cap U_j$, use one primitive near the common
central image. Since the first-order jets of the two
maps agree after $s_j=A s_i$, the quadratic terms
of the Taylor expansion of $F$ involving its Hessian
cancel. The difference of the second-order coefficients
is the differential $\dd F=\theta$ evaluated on the
second-order tangent vector above. Equation
\eqref{eq:elliptic-trace-value} gives
\begin{equation}\label{eq:elliptic-projective-transition}
 A^2H_j-H_i=\varepsilon\frac{\kappa}{6}\{\phi,z_i\}.
\end{equation}
Put $Q_i=-6\varepsilon H_i/\kappa$. Then
\begin{equation}\label{eq:relative-projective-connection}
 Q_i=(\phi')^2Q_j+\{\phi,z_i\}.
\end{equation}
This is the transition law for a holomorphic projective
connection on the fibers of $P/B$.

For completeness, the local equation
$u''+\tfrac12Q_i u=0$ has two independent solutions
depending holomorphically on the base parameter $b$.
Their ratio is a local projective coordinate with
Schwarzian $Q_i$. Equation
\eqref{eq:relative-projective-connection} makes the
resulting projective coordinates differ by projective
linear transformations on overlaps. The functions
$Q_i$ consequently define a holomorphic relative
projective structure, or a holomorphic section of
$m^*\mathcal P_h\to B$. Proposition
\ref{prop:no-relative-projective} excludes such a section.
The contradiction proves $c_\alpha=0$ for every $\alpha$.

The curve $B$ can be chosen through general points of
the fine genus-$h$ moduli space, and $p$ ranges over
all fibers of $P\to B$. The preceding argument therefore
annihilates the elliptic-modulus evaluation on a dense
open of $\Delta_1^\circ$. Regularity on the finite normal
model, together with Lemma~\ref{lem:goingdown}, extends
the vanishing to every finite component over the smooth
elliptic-tail stratum. Since $v_E$ spans the elliptic
tangent, the lemma follows.
\end{proof}

\subsection{Three boundary curves}

Assume $g\geq5$ and put $h=g-1$. Write $\lambda$ for the first
Chern class of the Hodge bundle, $\delta_{\rm irr}$ for the
irreducible boundary class and $\delta_i$ for the separating
class of type $i+(g-i)$. By \cite[Theorem~2.2 and formula~(3.15)]{AC}
we can write
\begin{equation}\label{eq:class}
 D_{\mathcal B}=a\lambda-b_0\delta_{\rm irr}
                   -\sum_{i=1}^{\lfloor g/2\rfloor} b_i\delta_i
         \quad\text{in }H^2(\overline\M_g,\mathbb R).
\end{equation}
We test this class on three families. For reference, the degrees
of the relevant divisor classes are
\[
\begin{array}{l|rrr}
 \text{varying datum}&\lambda&\delta_{\rm irr}&\delta_1\\ \hline
 \text{two points of the normalization}&0&-(2h-2)(d_1+d_2)&0\\
 \text{attachment of a fixed elliptic tail}&0&0&-(2h-2)\\
 \text{elliptic modulus}&e&12e&-e
\end{array}
\]
Here $d_1,d_2$ are the degrees of the two moving points and $e>0$
is a Hodge degree. The classes $\delta_i$ with $i\geq2$ have degree
zero in all three rows. We give the details, including why
$D_{\mathcal B}$ has degree zero in every row.

\smallskip\noindent
\emph{Two points on a fixed normalization.}
Choose a smooth genus-$h$ curve $C$ with a finite map to an elliptic
curve as in Section~\ref{sec:separation}. Use Lemma~\ref{lem:config}
to obtain a complete curve $B$ of pairs $(p_1,p_2)$ on $C$, with
$p_1\ne p_2$ everywhere and $\deg(p_i\colon B\to C)=d_i>0$.
Identify $p_1$ and $p_2$. The ordered clutching source is
$\M_{h,2}$. By Corollary~\ref{prop:boundary-specialization} the
specialized forms are admissible there. Applying the vertical
vanishing theorem to each forgetful map to $\M_{h,1}$ annihilates
both point motions since $h\geq4$. These span the directions
traversed by $B$. Formula~\eqref{eq:degree} gives degree zero.

The Hodge bundle of this nodal family is an extension of the
trivial residue line by the constant space $H^0(C,K_C)$.
The normal line of the persistent node is
$p_1^*T_C\otimes p_2^*T_C$, by the smoothing parameter calculation,
and there are no other nodes. This gives the first row and
\[
                       0=b_0(2h-2)(d_1+d_2).
\]
In particular $b_0=0$.

\smallskip\noindent
\emph{A moving attachment.}
Attach a fixed pointed elliptic curve $(E,0)$ to $C$ at a variable
$p\in C$. The restricted system on $\M_{h,1}\times\{(E,0)\}$ is
admissible, so vertical vanishing again gives degree zero.
The Hodge bundle is constant and the persistent normal line is
$T_C\otimes T_0 E$. This gives the second row, hence $b_1=0$.

\smallskip\noindent
\emph{A varying elliptic curve.}
Fix $(C,p)$ and attach the universal pointed elliptic curve over
a smooth complete modular curve $J$ finite over $\overline\M_{1,1}$.
Lemma~\ref{lem:elliptic-variation} gives zero along the smooth
elliptic locus. On the finite lift of $J$ in \eqref{eq:degree}
the differentials extend holomorphically across the cusps. Thus
their integrals vanish on the complete curve as well.

Write $e$ for the degree on $J$ of the elliptic Hodge line. The
cotangent line at the origin equals this line by evaluation, and
the discriminant has class twelve times its first Chern class,
so $e>0$. Each cusp contributes the degeneration of the elliptic
curve to the irreducible boundary. The persistent node has normal
line $T_p C$ tensored with the dual of the elliptic cotangent line.
The direct sum description of the Hodge bundle now gives the last
row. These are the usual clutching formulas
\cite[Lemmas~3.2--3.3 and Proposition~3.11]{AC}. We obtain
\[
                        0=(a-12b_0+b_1)e .
\]
It follows that $a=0$.

\begin{proposition}\label{prop:unmarked}
Every admissible multivalued one-form on $\M_g$ vanishes for
$g\geq5$.
\end{proposition}

\begin{proof}
Equation~\eqref{eq:class} with $a=0$ has zero restriction to
$\M_g$. Suppose a branch were nonzero. Choose a general point of
a fine level away from the branch locus with a tangent line on
which that branch is nonzero. Take the complete curve supplied by
Lemma~\ref{lem:completelefschetz} and a finite lift through the
chosen sheet. One of the integrals in \eqref{eq:degree} is strictly
positive. This contradicts the zero degree of the class.
\end{proof}

\subsection{Forgetting the markings}

\begin{proof}[Proof of Theorem~\ref{thm:geometry}(\ref{part:global})]
It remains to pass from $\M_g$ to $\M_{g,n}$ for $n>0$. Work on a
common symplectic level and let
$\pi\colon U=\M_{g,n}[\ell]\to S=\M_g[\ell]$ forget all markings.
This is smooth with geometrically connected configuration fibers.
Adjoin all conjugates of an admissible form over $U$. By
part~\ref{part:vertical}, applied to each mark separately, every
branch annihilates the relative tangent bundle of $\pi$.

On a local product chart write the branches as
$\beta_j=\sum_k h_{jk}\,\dd s_k$ in base coordinates $s_k$. On
the unramified locus closedness gives
$\partial h_{jk}/\partial z_i=0$ for each fiber coordinate $z_i$.
The polynomial
\[
                  \prod_j\left(T-\sum_k h_{jk}v_k\right)
\]
in formal variables $T,v_k$ has regular, single-valued coefficients
on $U$ in the chosen frame, by Galois invariance and normality.
Their vertical derivatives vanish everywhere. Hence they are
constant on the connected fibers. Algebraically, the two pullbacks
to $U\times_S U$ agree since they agree on complex points and the
fiber product is smooth. Faithfully flat descent gives a monic
polynomial of symmetric differentials on $S$.

Its roots are a finite multiset of multivalued one-forms on $S$.
Indeed factorization into linear factors holds over an extension
of the generic field after pullback to $U$. The equations for the
coefficients of such a factorization therefore have a solution over
$\overline{\C(S)}$, defined over a finite extension. Evaluation on
the frame vectors gives integrality of the root coefficients.
To see projective holomorphicity, choose a smooth projective model
of this splitting field. Over its generic point lift to the original
splitting cover on $U$, matching the chosen root to one of the
original forms. A closed point of the nonempty generic fiber gives
a generically finite multisection. Resolving the graph in projective
models yields a generically finite proper cover on which the chosen
root is holomorphic. A pole along a divisor would persist on a
divisor dominating it, as in
Corollary~\ref{prop:boundary-specialization}. Thus the roots are
admissible on $S$.

Proposition~\ref{prop:unmarked} annihilates them all. Pulling back
the polynomial gives a pure power of $T$, so every original branch
vanishes. This finishes the proof of Theorem~\ref{thm:geometry} and
hence of both character theorems.
\end{proof}

%% file: references.tex
\phantomsection